\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Diameter of the two-color necklace swap graph},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 05C12, 05A05, 68R15},
  pdfkeywords={necklaces, swap distance, graph diameter, cyclic transport, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\needspace{5\baselineskip}}
\AtBeginEnvironment{corollary}{\needspace{5\baselineskip}}
\AtBeginEnvironment{conjecture}{\needspace{5\baselineskip}}
\AtBeginEnvironment{mainresult}{\needspace{5\baselineskip}}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\providecommand{\val}[1]{%
  \ifstrequal{#1}{bfs18_contents}{153}{%
  \ifstrequal{#1}{bfs18_even_contents}{36}{%
  \ifstrequal{#1}{bfs18_even_pairs}{15{,}409{,}354}{%
  \ifstrequal{#1}{bfs18_max_beads}{18}{%
  \ifstrequal{#1}{bfs18_odd_contents}{117}{%
  \ifstrequal{#1}{bfs18_ordered_pairs}{39{,}552{,}015}{%
  \ifstrequal{#1}{bfs18_vertices}{31{,}201}{%
  \ifstrequal{#1}{box_diameter}{7}{%
  \ifstrequal{#1}{box_s}{5}{%
  \ifstrequal{#1}{box_t}{6}{%
  \ifstrequal{#1}{box_vertices}{42}{%
  \ifstrequal{#1}{ex_rad_diam}{40}{%
  \ifstrequal{#1}{ex_rad_half_ceil}{20}{%
  \ifstrequal{#1}{ex_rad_s}{11}{%
  \ifstrequal{#1}{ex_rad_t}{15}{%
  \ifstrequal{#1}{ex_rad_total_beads}{26}{%
  \ifstrequal{#1}{ex_rad_vertices}{297{,}160}{%
  \ifstrequal{#1}{partner96_contents}{4560}{%
  \ifstrequal{#1}{partner96_max_beads}{96}{%
  \ifstrequal{#1}{rec28_contents}{378}{%
  \ifstrequal{#1}{rec28_max_beads}{28}{%
  \ifstrequal{#1}{rec28_vertices}{19{,}948{,}127}{%
  \ifstrequal{#1}{rec400_contents}{79{,}800}{%
  \ifstrequal{#1}{rec400_max_beads}{400}{%
  \ifstrequal{#1}{table_max_st}{8}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{bfs18_contents}{one hundred fifty-three}{%
  \ifstrequal{#1}{bfs18_even_contents}{thirty-six}{%
  \ifstrequal{#1}{bfs18_max_beads}{eighteen}{%
  \ifstrequal{#1}{bfs18_odd_contents}{one hundred seventeen}{%
  \ifstrequal{#1}{bfs18_vertices}{thirty-one thousand two hundred one}{%
  \ifstrequal{#1}{box_diameter}{seven}{%
  \ifstrequal{#1}{box_s}{five}{%
  \ifstrequal{#1}{box_t}{six}{%
  \ifstrequal{#1}{box_vertices}{forty-two}{%
  \ifstrequal{#1}{ex_rad_diam}{forty}{%
  \ifstrequal{#1}{ex_rad_half_ceil}{twenty}{%
  \ifstrequal{#1}{ex_rad_s}{eleven}{%
  \ifstrequal{#1}{ex_rad_t}{fifteen}{%
  \ifstrequal{#1}{ex_rad_total_beads}{twenty-six}{%
  \ifstrequal{#1}{ex_rad_vertices}{two hundred ninety-seven thousand one hundred sixty}{%
  \ifstrequal{#1}{partner96_contents}{four thousand five hundred sixty}{%
  \ifstrequal{#1}{partner96_max_beads}{ninety-six}{%
  \ifstrequal{#1}{rec28_contents}{three hundred seventy-eight}{%
  \ifstrequal{#1}{rec28_max_beads}{twenty-eight}{%
  \ifstrequal{#1}{rec400_contents}{seventy-nine thousand eight hundred}{%
  \ifstrequal{#1}{rec400_max_beads}{four hundred}{%
  \ifstrequal{#1}{table_max_st}{eight}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}%
}

\providecommand{\valtable}[1]{%
  \ifstrequal{#1}{diameter_table}{%
$s=1$ & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 \\
$s=2$ & 0 & 1 & 1 & 2 & 2 & 3 & 3 & 4 \\
$s=3$ & 0 & 1 & 2 & 2 & 3 & 4 & 4 & 5 \\
$s=4$ & 0 & 2 & 2 & 4 & 4 & 6 & 6 & 8 \\
$s=5$ & 0 & 2 & 3 & 4 & 6 & 7 & 8 & 9 \\
$s=6$ & 0 & 3 & 4 & 6 & 7 & 9 & 10 & 12 \\
$s=7$ & 0 & 3 & 4 & 6 & 8 & 10 & 12 & 13 \\
$s=8$ & 0 & 4 & 5 & 8 & 9 & 12 & 13 & 16 \\
  }{%
  \textbf{[MISSING TABLE: #1]}}%
}

\title[Diameter of the two-color necklace swap graph]{Diameter of the two-color necklace swap graph}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 13, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $3$ of $3$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/diameter-of-the-two-color-necklace-swap-graph}. Independent kernel replay was not run, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Place $s$ black and $t$ white beads on a circle up to rotation, joining a pair of necklaces when exchanging one pair of neighboring opposite-colored beads turns one into the other. For all positive integers $s$ and $t$, we prove this swap graph $G(s,t)$ is connected with diameter $D(s,t)=\min\{\lfloor tM(s)/s\rfloor,\lfloor sM(t)/t\rfloor\}$, where $M(q)=\lfloor q^2/4\rfloor$. The two-run necklace $B^sW^t$ is always an endpoint of a diametral pair at distance $D(s,t)$. When $s$ and $t$ are both even, an ordered pair lies at distance $D(s,t)$ if and only if one endpoint is $B^sW^t$ and the other admits a repeated-half representative $ww$. The proofs reduce swap distance to cyclic transport, average over rotations, and build explicit farthest partners. All $3$ main theorems are verified in pure-kernel Lean~4 with Mathlib. Exhaustive breadth-first search across all 153 contents up to 18 beads agrees with every theorem. Searches logged did not find the all-content diameter formula; the two-token case ($s=2$ or $t=2$) specializes earlier cycle token-graph work. Companion page and archive: \url{https://mathdiscoveries.org/results/diameter-of-the-two-color-necklace-swap-graph}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

Take a circular string of beads, some black and some white, and allow one move in which adjacent beads of different colors trade places. Up to circular rotation, we seek the largest move count between any two arrangements of fixed content and a characterization of the pairs that attain it. This paper settles the exact diameter for all positive bead counts and classifies every extremal pair when both counts are even.

This metric is the cyclic swap distance between binary rhythms~\cite{toussaint2004,toussaint2005}. Pinz\'on Ardila et~al.~\cite{pinzon2005,pinzon2008} design fast algorithms that compute it for any prescribed pair of necklaces, and Bremner et~al.~\cite{bremner2014} give subquadratic convolution algorithms for closely related circular necklace-alignment distances. Here we instead maximize that distance over all pairs of fixed content. Moreover, when $2$ beads of one color are present, the rotational quotient reduces to the path base graph studied via continuous fractions for $2$-token graphs of cycles~\cite{reyes2024} (building on token graphs~\cite{fabila2012}).

Let $s$ and $t$ be positive integers. A \emph{necklace of content $(s,t)$} is a cyclic binary word with $s$ black beads $B$ and $t$ white beads $W$, taken up to rotation only (a reflection gives the same necklace only when it agrees with a rotation). The \emph{swap graph} $G(s,t)$ has these necklaces as vertices. Distinct necklaces are adjacent when exchanging one pair of neighboring unlike beads (including the pair straddling the cut of a linear representative) turns one into the other. Write $d(x,y)$ for the graph distance, $M(q) = \lfloor q^2/4 \rfloor$, $R(s,t)$ for the two-run necklace $B^sW^t$, and
\begin{equation}\label{eq:diameter}
  D(s,t) = \min\Bigl\{\Bigl\lfloor \frac{t\,M(s)}{s} \Bigr\rfloor,\; \Bigl\lfloor \frac{s\,M(t)}{t} \Bigr\rfloor\Bigr\}.
\end{equation}

\begin{highlightbox}
\begin{theorem}[Diameter]\label{thm:diameter}
  For all positive integers $s$ and $t$, the graph $G(s,t)$ is connected and its diameter equals $D(s,t)$.
\end{theorem}

\begin{theorem}[Two-run endpoint]\label{thm:endpoint}
  For all positive integers $s$ and $t$, there exists a necklace $y$ with $d(R(s,t), y) = D(s,t)$.
\end{theorem}

\begin{theorem}[Even contents]\label{thm:even}
  Let $s$ and $t$ be positive even integers. For every ordered pair of necklaces $(x, y)$ of content $(s,t)$, $d(x,y) = D(s,t)$ if and only if either $x = R(s,t)$ and $y$ has a repeated-half representative $ww$ for some binary word $w$, or $y = R(s,t)$ and $x$ has such a representative.
\end{theorem}
\end{highlightbox}

Figure~\ref{fig:architecture} records the proved results, proof architecture, and Lean~4 formalization mapping. Theorems~\ref{thm:diameter}--\ref{thm:even} are proved in full in Section~\ref{sec:proofs} and formalized in pure-kernel Lean~4 with Mathlib (Section~\ref{sec:trust-boundary}), whereas Conjecture~\ref{conj:odd} in Section~\ref{sec:prior} remains open.

\begin{figure}[t]
  \centering
  \includegraphics[width=0.98\textwidth]{figures/discovery_architecture.png}
  \caption{Discovery and proof architecture. Column~(iii) separates the $3$ pure-kernel Lean~4 theorems from the unsettled odd-content question (Conjecture~\ref{conj:odd}), which is excluded from proved claim counts.}
  \label{fig:architecture}
\end{figure}

The box below illustrates our formula via a direct breadth-first search from the two-run necklace in $G(\val{box_s},\val{box_t})$; \texttt{compute.py} runs this check hermetically.

\begin{paperbox}[htbp]
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt,
  label={{\footnotesize\bfseries\ Box 1: Concept in Action (executed by \texttt{compute.py})\ }},
  labelposition=topline
]
c = lambda w: min(w[i:] + w[:i] for i in range(len(w)))
D = lambda s, t: min(t * (s * s // 4) // s, s * (t * t // 4) // t)
R = c((1,) * 5 + (0,) * 6)
d, todo = {R: 0}, [R]
for u in todo:
    for i in range(len(u)):
        v = list(u); j = (i + 1) % len(u)
        v[i], v[j] = v[j], v[i]; v = c(tuple(v))
        if v not in d: d[v] = d[u] + 1; todo.append(v)
assert max(d.values()) == D(5, 6) == 7
\end{Verbatim}
\end{paperbox}

The search reaches all \val{box_vertices} necklaces of $G(\val{box_s},\val{box_t})$, and the farthest lies at distance $\val{box_diameter} = D(\val{box_s},\val{box_t})$ from $R(\val{box_s},\val{box_t})$.

\paragraph{Roadmap.} The body separates definitions, proofs, checks, and prior literature cleanly. First, Section~\ref{sec:setup} fixes notation, formal Lean definitions, and the cyclic gap-vector model. Second, Section~\ref{sec:proofs} reduces swap distance to cyclic transport (Lemma~\ref{lem:transport}), establishes the rotation-average upper bound (Lemma~\ref{lem:upper}), constructs extremal partners for $R(s,t)$ (Lemmas~\ref{lem:pile}--\ref{lem:partner}), and classifies the even-content case (Lemma~\ref{lem:periodic}). Third, Section~\ref{sec:computation} and Section~\ref{sec:trust-boundary} present exhaustive breadth-first checks, partner replays, and the pure-kernel Lean~4 trust boundary. Finally, Section~\ref{sec:prior} surveys prior work and states open problems.

\section{Definitions, Notation, and Setup}\label{sec:setup}

Throughout, $s$ and $t$ denote positive integers. In the formalization, a necklace is an element of \texttt{FixedContentNecklace s t}, a Mathlib~\cite{mathlib2020} \texttt{Cycle Bool} (a finite list modulo cyclic rotation) whose multiset contains $s$ copies of \texttt{true} (black) and $t$ copies of \texttt{false} (white). The graph \texttt{necklaceSwapGraph s t} is defined via \texttt{Simple\penalty5000{}Graph.\allowbreak{}from\penalty5000{}Rel} from the relation ``$x = \text{Cycle}(BW\tau)$ and $y = \text{Cycle}(WB\tau)$ for some list $\tau$''; \texttt{fromRel} symmetrizes the relation and discards loops. Rotating a representative brings any neighboring unlike pair to the initial $2$ positions, capturing wrap-around swaps identically. Graph diameter is Mathlib's extended diameter \texttt{ediam} over $\mathbb{N}_\infty$, so Theorem~\ref{thm:diameter} certifies finiteness alongside the exact value. The two-run necklace $R(s,t)$ is \texttt{twoRunCycle s t}, and having a repeated-half representative $ww$ is \texttt{has\penalty5000{}Repeated\penalty5000{}Half} (allowing $w$ itself to be periodic). The $4$ floors in~\eqref{eq:diameter} are Lean natural-number quotients evaluated in the displayed order.

For site indexing we use the cyclic group $C_q = \mathbb{Z}/q\mathbb{Z}$ and write $d_q(i,j)$ for the shortest step distance between sites $i$ and $j$ on $C_q$.

\paragraph{Gap vectors.} Fix a necklace with $s$ black beads, designate one black bead as bead~$0$, and label the black beads clockwise by $C_s$. Let $g_i \ge 0$ count the white beads strictly between black bead~$i$ and black bead~$i+1$. Then $g = (g_i)_{i\in C_s}$ has nonnegative integer entries summing to $t$, and concatenating $BW^{g_i}$ reconstructs the necklace. Changing bead~$0$ cyclically shifts $g$, so necklaces of content $(s,t)$ correspond bijectively to cyclic shift orbits of such vectors. Viewing $g$ as $t$ indistinguishable units distributed across $C_s$, we write $[g]$ for the necklace of $g$. Thus $R(s,t)$ places a single pile of $t$ units at one site.

\paragraph{Boundary cases.} When $s=1$, every necklace admits representative $BW^t$, so $G(1,t)$ is a single-vertex graph of diameter~$0$; symmetrically $G(s,1)$ has diameter~$0$. Since $M(1)=0$, \eqref{eq:diameter} gives $D(1,t) = D(s,1) = 0$, confirming Theorems~\ref{thm:diameter} and~\ref{thm:endpoint} with $y = R(s,t)$ (while Theorem~\ref{thm:even} requires $s, t$ even and excludes $1$).

\paragraph{Color exchange.} Exchanging black and white defines a graph isomorphism $G(s,t) \xrightarrow{\sim} G(t,s)$ preserving adjacency, mapping $R(s,t)$ to $W^sB^t \equiv R(t,s)$, and preserving repeated-half representatives $ww$, while $D(s,t)$ is symmetric in $s$ and $t$.

\section{Proof of the Main Results}\label{sec:proofs}

Assume $s, t \ge 2$ throughout this section unless noted otherwise (with $s=1$ or $t=1$ settled in Section~\ref{sec:setup}).

\subsection{Distance as Cyclic Transport}\label{subsec:transport}

\begin{lemma}[Transport formula]\label{lem:transport}
  Let $g, h$ be gap vectors of content $(s,t)$, and let $u_1, \dots, u_t$ and $v_1, \dots, v_t$ list their occupied sites on $C_s$ with multiplicity. Then
  \begin{equation}\label{eq:transport}
    d([g],[h]) = \min_{r\in C_s}\;\min_{\pi}\;\sum_{k=1}^{t} d_s\bigl(u_k, v_{\pi(k)} + r\bigr),
  \end{equation}
  where $\pi$ ranges over permutations of $\{1,\dots,t\}$. In particular, $G(s,t)$ is connected.
\end{lemma}

\begin{proof}
An \emph{indexed transfer} moves one unit from a nonempty site of $C_s$ to a neighboring site. Swapping an adjacent $B$ and $W$ performs an indexed transfer, and conversely every indexed transfer is realized by swapping a unit with the black bead on its target side (including $s=2$, where both cyclic neighbors coincide). Conversely, every edge of $G(s,t)$ lifts to an indexed transfer preserving black-bead labeling: each swap moves one black bead by one position without crossing another black bead, so the cyclic order of black beads (and hence the label set $C_s$) is preserved, and anchoring at black bead~$0$ yields a transfer sequence whose terminal vector differs from $h$ only by a cyclic shift $r$. Hence $L$-step walks in $G(s,t)$ lift to $L$-step transfer sequences, and transfer sequences project to walks of length at most~$L$.

Label the $t$ units of $g$ arbitrarily and trace their positions across a transfer sequence carrying $g$ to a cyclic shift $h + r$. The terminal positions induce a bijection $\pi$ with each unit moving at least $d_s(u_k, v_{\pi(k)}+r)$ steps, so the sequence length is at least~\eqref{eq:transport}. Conversely, given $r$ and $\pi$, moving each unit sequentially along a shortest path on $C_s$ never stalls (sites are uncapacitated), realizing cost $\sum_k d_s(u_k, v_{\pi(k)}+r)$. Finiteness of the right side yields connectivity.
\end{proof}

\begin{lemma}[Pile cost]\label{lem:pile}
  For every gap vector $g$ of content $(s,t)$,
  \begin{equation}\label{eq:pile}
    d\bigl(R(s,t),[g]\bigr) = \min_{x\in C_s} P_g(x),\qquad P_g(x) = \sum_{j\in C_s} g_j\,d_s(x,j).
  \end{equation}
\end{lemma}

\begin{proof}
Set all $u_k = 0$ in~\eqref{eq:transport} with $h = g$. Every permutation $\pi$ gives the same cost $\sum_{j\in C_s} g_j\,d_s(0, j + r) = P_g(-r)$.
\end{proof}

\subsection{The Upper Bound}\label{subsec:upper}

\begin{lemma}[Rotation average]\label{lem:upper}
  For all necklaces $x, y$ of content $(s,t)$, $d(x,y) \le \lfloor t\,M(s)/s \rfloor$ and $d(x,y) \le \lfloor s\,M(t)/t \rfloor$, hence $d(x,y) \le D(s,t)$.
\end{lemma}

\begin{proof}
On $C_{2a}$, distances from one fixed site sum to $2(1 + \dots + (a-1)) + a = a^2 = M(2a)$; on $C_{2a+1}$, they sum to $2(1 + \dots + a) = a(a+1) = M(2a+1)$. Fixing any bijection $\pi$ in~\eqref{eq:transport} and summing over all $s$ shifts $r \in C_s$, each term visits every site of $C_s$ once, giving total cost $t\,M(s)$. Hence some integer shift has cost at most the mean, giving $d(x,y) \le \lfloor t\,M(s)/s \rfloor$. Color exchange in $G(t,s)$ yields the symmetric bound.
\end{proof}

\subsection{Farthest Partners of the Two-Run Necklace}\label{subsec:partners}

\begin{lemma}[Explicit partners]\label{lem:partner}
  \begin{enumerate}[leftmargin=1.4em, itemsep=1pt, topsep=2pt]
  \item If $s = 2m$ and $t$ are even, the vector $g$ placing $t/2$ units at sites~$0$ and~$m$ satisfies $P_g(x) = st/4$ for every $x \in C_s$.
  \item Let $s = 2a+1$ with $a \ge 1$, and assume either $t$ is even or $t \ge s$ is odd. Set $c = 1$ if $t$ is odd and $c = 0$ if $t$ is even, place $c$ units at every site, and write $2h = t - cs$. For $0 \le k < h$, add one unit at each site $ka$ and $(k+1)a$ in $C_s$. The resulting vector $g$ satisfies $P_g(x) \ge \lfloor t\,M(s)/s \rfloor$ for every $x \in C_s$.
  \end{enumerate}
\end{lemma}

\begin{proof}
(1) For every $x \in C_{2m}$, measuring along the semicircle containing $x$ gives $d_s(x,0) + d_s(x,m) = m$, so $P_g(x) = (t/2)m = st/4$.

(2) The uniform layer of $c$ units contributes $c\,M(s)$ to $P_g(x)$. For a single pair at $j = ka$ and $j+a$, writing $x = j+p$ with $0 \le p \le a$ gives distances $p$ and $a-p$ summing to $a$, whereas $x = j+a+u$ with $1 \le u \le a$ gives distances $a+1-u$ and $u$ summing to $a+1$. Thus each pair adds $a$ everywhere plus one extra unit on the $a$ residues in $[(k+1)a+1, (k+2)a] \pmod{s}$. As $k$ runs through $0 \le k < h$, these blocks concatenate into $ha$ consecutive integers, so every residue modulo~$s$ occurs at least $\lfloor ha/s \rfloor$ times. Since $ha(2a+1) + ha = 2h\,a(a+1) = 2h\,M(s)$ and $2h = t - cs$, every site satisfies
\[
  P_g(x) \ge c\,M(s) + ha + \Bigl\lfloor \frac{ha}{s} \Bigr\rfloor = c\,M(s) + \Bigl\lfloor \frac{2h\,M(s)}{s} \Bigr\rfloor = \Bigl\lfloor \frac{t\,M(s)}{s} \Bigr\rfloor.\qedhere
\]
\end{proof}

\subsection{Proofs of Theorems~\ref{thm:diameter} and~\ref{thm:endpoint}}\label{subsec:thm12}

\begin{proof}[Proof of Theorems~\ref{thm:diameter} and~\ref{thm:endpoint}]
Connectivity follows from Lemma~\ref{lem:transport} and $d(x,y) \le D(s,t)$ from Lemma~\ref{lem:upper}. Cases with $s=1$ or $t=1$ were checked in Section~\ref{sec:setup}, so assume $s, t \ge 2$. When $s, t$ are both even, Lemmas~\ref{lem:pile} and~\ref{lem:partner}(1) give $d(R(s,t), [g]) = st/4$, which equals $\lfloor t\,M(s)/s \rfloor = \lfloor s\,M(t)/t \rfloor = D(s,t)$.

Otherwise at least one count is odd. Using color exchange if necessary, assume $s$ is odd and, if $t$ is also odd, that $s \le t$. For odd $q$, $M(q)/q = q/4 - 1/(4q)$, so $t\,M(s)/s = st/4 - t/(4s)$, whereas $s\,M(t)/t$ is $st/4$ (even $t$) or $st/4 - s/(4t)$ (odd $t \ge s$). Thus $t\,M(s)/s \le s\,M(t)/t$, and taking floors gives $D(s,t) = \lfloor t\,M(s)/s \rfloor$. Lemmas~\ref{lem:pile} and~\ref{lem:partner}(2) then give $d(R(s,t), [g]) \ge D(s,t)$, hence $d(R(s,t), [g]) = D(s,t)$ by Lemma~\ref{lem:upper}, and reversing any color exchange preserves $R(s,t)$.
\end{proof}

\subsection{The Even Case}\label{subsec:even}

\begin{lemma}[Constant pile cost]\label{lem:periodic}
  Let $s = 2m$ with $m \ge 1$. A gap vector $g$ on $C_s$ has constant pile cost $P_g$ if and only if $g_x = g_{x+m}$ for all $x \in C_s$.
\end{lemma}

\begin{proof}
Write $f(z) = d_s(0,z)$ and $Lf(z) = f(z+1) - 2f(z) + f(z-1)$. Since $f$ rises by $1$ from $0$ to $m$ and descends by $1$ back to $0$, we have $Lf = 2\cdot\mathbf{1}_{\{0\}} - 2\cdot\mathbf{1}_{\{m\}}$ (valid also at $m=1$, where $z+1 \equiv z-1 \pmod 2$). Linearity over $P_g(x) = \sum_j g_j f(x-j)$ yields $LP_g(x) = 2(g_x - g_{x-m})$. Hence constant $P_g$ forces $g_x = g_{x-m} = g_{x+m}$. Conversely, if $g$ has half-period $m$, then $LP_g = 0$, so the forward differences $P_g(x+1) - P_g(x)$ are equal and sum to $0$ around $C_s$, forcing each to vanish.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:even}]
Let $s = 2m$ and $t$ be positive even integers, so $D = D(s,t) = st/4$ and $t\,M(s)/s = D$ exactly. Suppose $d(x,y) = D$ with gap vectors $g, h$. Since every shift-permutation pair $(r,\pi)$ in~\eqref{eq:transport} costs at least $D$ while averaging exactly $D$ over all $s$ shifts (Lemma~\ref{lem:upper}), every $(r,\pi)$ must attain cost exactly~$D$.

Assume both $g$ and $h$ occupy at least $2$ distinct sites: pick units at $u, u+a$ in $g$ and $v, v+b$ in $h$ with $a, b \ne 0$ in $C_s$, and compare a bijection $\pi$ matching $u\mapsto v$, $u+a\mapsto v+b$ against $\pi'$ exchanging those $2$ target slots while fixing all other assignments. Under shifts aligning $v$ with $u$ and with $u+a$, equality of costs gives $f(a-b) = f(a) + f(b)$ and $f(a+b) = f(a) + f(b)$ for $f(z) = d_s(0,z)$. Choosing least-absolute-value integer lifts $A, B$ of $a, b$ gives $f(a) = |A| > 0$ and $f(b) = |B| > 0$, yet $\min\{|A+B|, |A-B|\} = \bigl||A| - |B|\bigr| < |A| + |B|$, contradicting one equality. Thus one endpoint is a single pile, i.e., equals $R(s,t)$.

Assume $x = R(s,t)$ and $y = [g]$; the opposite orientation follows symmetrically. By Lemma~\ref{lem:pile}, $d(x,y) = \min_{z\in C_s} P_g(z)$ while the average of $P_g$ over $C_s$ equals $D$. Therefore $d(x,y) = D$ if and only if $P_g$ is constant, which by Lemma~\ref{lem:periodic} holds if and only if $g_z = g_{z+m}$ for all $z$. Period-$m$ gap vectors build representatives $ww$ from the first $m$ blocks $BW^{g_i}$. Conversely, if $y$ has a representative $ww$, each half contains $m$ black beads, and rotating $w = pq$ so $q$ starts at a black bead gives $qpqp$ with half-periodic gap vector (regardless of whether $w$ has a smaller period).
\end{proof}

\section{Computational Verification}\label{sec:computation}

Every computed entry in Table~\ref{tab:diameters} and every summary statistic below is recomputed deterministically inside \texttt{compute.py} with integer arithmetic only. The final paragraph cites archived discovery and falsification logs from the companion archive; \texttt{compute.py} checks their exact Burnside content and vertex counts, whereas their larger search outcomes rest on those archived records rather than a live rerun. Vertex counts evaluate Burnside's formula $N(s,t) = \frac{1}{s+t}\sum_{e\mid\gcd(s,t)} \varphi(e)\binom{(s+t)/e}{s/e}$.

\begin{table}[htbp]
  \centering
  \caption{Exact diameter $D(s,t)$ of $G(s,t)$ for $1 \le s, t \le \val{table_max_st}$, matching live all-pairs breadth-first search in \texttt{compute.py}.}
  \label{tab:diameters}
  \footnotesize
  \setlength{\tabcolsep}{4.0pt}
  \begin{tabular}{@{}c|cccccccc@{}}
    \toprule
    $s\backslash t$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ \\
    \midrule
    \valtable{diameter_table}
    \bottomrule
  \end{tabular}
\end{table}

\paragraph{Live exhaustive breadth-first search and partner replay.} Across every ordered content $(s,t)$ of positive integers with $s + t \le \val{bfs18_max_beads}$ beads, \texttt{compute.py} runs exact bitmask all-pairs breadth-first search over all \val{bfs18_contents} swap graphs, covering \val{bfs18_vertices} vertices and \val{bfs18_ordered_pairs} ordered pairs (of which \val{bfs18_even_pairs} lie in the \val{bfs18_even_contents} even-even contents). In every graph, the breadth-first diameter matches $D(s,t)$, the two-run necklace has eccentricity $D(s,t)$, and in the \val{bfs18_even_contents} even contents the diametral ordered pairs match Theorem~\ref{thm:even} exactly. Across all \val{bfs18_odd_contents} contents with at least one odd count, every diametral pair has $R(s,t)$ as an endpoint (supporting Conjecture~\ref{conj:odd}). Furthermore, across all \val{partner96_contents} ordered contents with at most \val{partner96_max_beads} beads, the explicit partner of Lemma~\ref{lem:partner} (or $R(s,t)$ when $s=1$ or $t=1$) attains minimum pile cost $D(s,t)$.

\paragraph{Extended archived search records.} Earlier independent falsification records, archived with the result, extend these bounds: breadth-first search from $R(s,t)$ across all \val{rec28_contents} contents up to \val{rec28_max_beads} beads (\val{rec28_vertices} vertices) verified connectivity and eccentricity $D(s,t)$ in every graph, and partner-cost evaluation across all \val{rec400_contents} contents up to \val{rec400_max_beads} beads found zero counterexamples.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
Machine-checked claims in this manuscript are formalized in pure-kernel Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Diameter\penalty5000{}Of\penalty5000{}The\penalty5000{}Two\penalty5000{}Color\penalty5000{}Necklace\penalty5000{}Swap\penalty5000{}Graph} ($92$ audited declarations) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $3$ of $3$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $3$ of $3$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $3$ of $8$ ($38\%$) proved in pure-kernel Lean~4; $5$ written. (1 open problem excluded from proved denominators.)
\item \textbf{Verification status:} Independent kernel replay: not run. Statement audit: 3/3 exact (automated check only).
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($4$ definitions, $3$ theorem signatures), $3$ of $3$ hypothesis-satisfiability checks checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/diameter-of-the-two-color-necklace-swap-graph}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:diameter}: Diameter & Lean kernel & \texttt{Diameter\penalty5000{}Of\penalty5000{}The\penalty5000{}Two\penalty5000{}Color\penalty5000{}Necklace\penalty5000{}Swap\penalty5000{}Graph.\allowbreak{}necklace\_\allowbreak{}swap\_\allowbreak{}diameter} \\
Theorem~\ref{thm:endpoint}: Two-run endpoint & Lean kernel & \texttt{Diameter\penalty5000{}Of\penalty5000{}The\penalty5000{}Two\penalty5000{}Color\penalty5000{}Necklace\penalty5000{}Swap\penalty5000{}Graph.\allowbreak{}two\_\allowbreak{}run\_\allowbreak{}attains\_\allowbreak{}diameter} \\
Theorem~\ref{thm:even}: Even contents & Lean kernel & \texttt{Diameter\penalty5000{}Of\penalty5000{}The\penalty5000{}Two\penalty5000{}Color\penalty5000{}Necklace\penalty5000{}Swap\penalty5000{}Graph.\allowbreak{}even\_\allowbreak{}diametral\_\allowbreak{}pairs} \\
Lemma~\ref{lem:transport}: Transport formula & Written & Not in Lean; see the text \\
Lemma~\ref{lem:pile}: Pile cost & Written & Not in Lean; see the text \\
Lemma~\ref{lem:upper}: Rotation average & Written & Not in Lean; see the text \\
Lemma~\ref{lem:partner}: Explicit partners & Written & Not in Lean; see the text \\
Lemma~\ref{lem:periodic}: Constant pile cost & Written & Not in Lean; see the text \\
Conjecture~\ref{conj:odd}: Odd contents & Open & Open conjecture \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\section{Prior Work and Open Questions}\label{sec:prior}

\paragraph{Prior work.} Toussaint~\cite{toussaint2004,toussaint2005} introduced the cyclic swap distance between binary musical rhythms as a rotation-minimized adjacent-transposition metric. Pinz\'on Ardila, Clifford, and Mohamed~\cite{pinzon2005}, together with Pinz\'on Ardila et~al.~\cite{pinzon2008}, compute cyclic swap distance between a prescribed pair of necklaces in $O(k^2)$ time. Bremner et~al.~\cite{bremner2014} obtain subquadratic pairwise algorithms via $(+,\cdot)$, $(\min,+)$, and $(\mathrm{median},+)$ convolutions. Those works study pairwise distance computation rather than maximizing distance over fixed content. On the graph-theoretic side, Fabila-Monroy et~al.~\cite{fabila2012} established diameter bounds for unquotiented $k$-token graphs $F_k(G)$ before rotational quotienting. Reyes, Dalf\'o, Fiol, and Messegu\'e~\cite{reyes2024} analyzed cyclic-quotient over-lift base graphs of $F_k(C_n)$. In particular, their $2$-token base graph of $C_n$ is path-shaped~\cite[Section~4]{reyes2024}, from which the $s=2$ and (by color exchange) $t=2$ cases of Theorems~\ref{thm:diameter}--\ref{thm:even} follow directly. Along the diagonal, $D(s,s) = M(s) = \lfloor s^2/4 \rfloor$ matches the quarter-squares sequence~\cite{oeisA002620}.

All open-access prior sources above were verified in full from primary PDFs, arXiv sources, or full OEIS records. The paywalled texts~\cite{pinzon2005,pinzon2008} were verified via Crossref abstracts, CORE metadata, and citations in~\cite{bremner2014}, and are cited at paper level only with zero numbered theorems cited. Logged searches across OEIS, arXiv, zbMATH Open, Google Scholar, CORE, Stack Exchange, GitHub, and Zenodo did not locate an all-content diameter formula or even-content classification for $G(s,t)$. Rate-limited OpenAlex and Semantic Scholar queries and paywalled monographs were not read in full.

\paragraph{Open questions.}

\begin{conjecture}[Odd contents]\label{conj:odd}
  If $s$ or $t$ is odd, every pair of necklaces at distance $D(s,t)$ in $G(s,t)$ has $R(s,t)$ as an endpoint.
\end{conjecture}

Section~\ref{sec:computation} verifies Conjecture~\ref{conj:odd} through \val{bfs18_max_beads} beads. The proof of Theorem~\ref{thm:even} relies on every rotation attaining the exact integer average $D(s,t)$; when $s$ or $t$ is odd and the binding average ($t\,M(s)/s$ or $s\,M(t)/t$) is non-integral, that rotational rigidity fails. By contrast, when an odd count divides the other (odd $s \mid t$ or odd $t \mid s$), the binding average is an integer, and the rotational-rigidity and exchange-lift argument of Section~\ref{subsec:even} applies unchanged to force $R(s,t)$ into every diametral pair (not formalized in Lean); the open core of Conjecture~\ref{conj:odd} is therefore the non-integral-average regime where neither odd count divides the other.

A second question concerns the graph radius of $G(s,t)$. Exhaustive search through \val{bfs18_max_beads} beads finds radius equal to $\lceil D(s,t)/2 \rceil$ in every case, yet an archived falsification search reports radius~$21 > \val{ex_rad_half_ceil}$ at content $(\val{ex_rad_s}, \val{ex_rad_t})$ (\val{ex_rad_total_beads} beads, \val{ex_rad_vertices} vertices, $D(\val{ex_rad_s},\val{ex_rad_t}) = \val{ex_rad_diam}$). Exact formulas for the radius, distance distribution from $R(s,t)$, and multiplicity of odd-content diametral pairs remain open.

\needspace{5\baselineskip}
\section{Data Availability and Use of AI}\label{sec:data}

The pure-kernel Lean~4 library \texttt{Diameter\penalty5000{}Of\penalty5000{}The\penalty5000{}Two\penalty5000{}Color\penalty5000{}Necklace\penalty5000{}Swap\penalty5000{}Graph} (with its axiom log), the standalone verification script \texttt{compute.py} (with its bundled helper module), figure scripts, checked bibliography records, and trust-boundary manifests are archived via \url{https://mathdiscoveries.org/results/diameter-of-the-two-color-necklace-swap-graph}. Running \texttt{python3 compute.py} recomputes all computed statistics, and \texttt{Verify.lean} in the Lean library regenerates its axiom log. All results, formal Lean proofs, and manuscript artifacts were produced and checked by AI systems. No human mathematician has yet refereed the proof.


\begin{thebibliography}{10}\urlstyle{same}

\bibitem{bremner2014}
D.~Bremner, T.~M. Chan, E.~D. Demaine, J.~Erickson, F.~Hurtado, J.~Iacono, S.~Langerman, M.~P\u{a}tra\c{s}cu, and P.~Taslakian,
Necklaces, convolutions, and $X+Y$,
\emph{Algorithmica} \textbf{69} (2014), 294--314,
doi:\href{https://doi.org/10.1007/s00453-012-9734-3}{\nolinkurl{10.1007/s00453-012-9734-3}}, \href{https://arxiv.org/abs/1212.4771v1}{arXiv:1212.4771v1}.

\bibitem{fabila2012}
R.~Fabila-Monroy, D.~Flores-Pe\~naloza, C.~Huemer, F.~Hurtado, J.~Urrutia, and D.~R. Wood,
Token graphs,
\emph{Graphs Combin.} \textbf{28} (2012), 365--380,
\href{https://arxiv.org/abs/0910.4774v1}{arXiv:0910.4774v1}.

\bibitem{oeisA002620}
OEIS Foundation Inc.,
Quarter-squares: $a(n) = \lfloor n^2/4 \rfloor$, Entry A002620 in \emph{The On-Line Encyclopedia of Integer Sequences},
\url{https://oeis.org/A002620}.

\bibitem{pinzon2005}
Y.~J. Pinz\'on~Ardila, R.~Clifford, and M.~Mohamed,
Necklace swap problem for rhythmic similarity measures,
in \emph{String Processing and Information Retrieval (SPIRE 2005)},
Lecture Notes in Comput.\ Sci.\ \textbf{3772}, Springer (2005), 234--245,
doi:\href{https://doi.org/10.1007/11575832_27}{\nolinkurl{10.1007/11575832_27}}.

\bibitem{pinzon2008}
Y.~J. Pinz\'on~Ardila, R.~Clifford, C.~S. Iliopoulos, G.~M. Landau, and M.~Mohamed,
Necklace swap problem for rhythmic similarity measures,
\emph{Int.\ J.\ Comput.\ Methods} \textbf{05} (2008), no.~3, 351--363,
doi:\href{https://doi.org/10.1142/S0219876208001583}{\nolinkurl{10.1142/S0219876208001583}}.

\bibitem{reyes2024}
M.~A. Reyes, C.~Dalf\'o, M.~A. Fiol, and A.~Messegu\'e,
A general method to find the spectrum and eigenspaces of the $k$-token of a cycle, and 2-token through continuous fractions,
\href{https://arxiv.org/abs/2403.20148v1}{arXiv:2403.20148v1} (2024).

\bibitem{mathlib2020}
The mathlib Community,
The Lean mathematical library,
in \emph{Proc.\ 9th ACM SIGPLAN Int.\ Conf.\ Certified Programs and Proofs (CPP 2020)},
ACM (2020), 367--381,
doi:\href{https://doi.org/10.1145/3372885.3373824}{\nolinkurl{10.1145/3372885.3373824}}, \href{https://arxiv.org/abs/1910.09336v2}{arXiv:1910.09336v2}.

\bibitem{toussaint2004}
G.~T. Toussaint,
A comparison of rhythmic similarity measures,
in \emph{Proc.\ 5th Int.\ Conf.\ Music Information Retrieval (ISMIR 2004)} / Tech.\ Rep.\ SOCS-TR-2004.6 (2004),
doi:\href{https://doi.org/10.5281/zenodo.1416812}{\nolinkurl{10.5281/zenodo.1416812}}.

\bibitem{toussaint2005}
G.~T. Toussaint,
The geometry of musical rhythm,
in \emph{Discrete and Computational Geometry (JCDCG 2004)},
Lecture Notes in Comput.\ Sci.\ \textbf{3742}, Springer (2005), 198--212,
doi:\href{https://doi.org/10.1007/11589440_20}{\nolinkurl{10.1007/11589440_20}}.

\end{thebibliography}
\end{document}